\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage[textwidth=157mm,textheight=238mm,top=29mm,
            headheight=14pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm}

\usepackage{newpxtext,newpxmath}
\usepackage{microtype}
\usepackage{enumitem,booktabs,caption,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{titlesec}
\definecolor{ink}{HTML}{153F54}
\definecolor{sea}{HTML}{00695F}
\definecolor{rust}{HTML}{A33A27}
\definecolor{slate}{HTML}{485761}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
            pdfdisplaydoctitle=true,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A 5/2-Competitive Algorithm for Closed Online TSP with Unknown Locations},
  pdfauthor={AI-generated research manuscript},
  pdfsubject={Deterministic competitive analysis for point requests in a symmetric metric},
  pdfkeywords={online traveling salesman problem, OLTSP, closed online TSP, unknown locations, SmartStart, service priority, bit complexity}}
\ifdefined\pdfinfoomitdate \pdfinfoomitdate=1 \fi
\ifdefined\pdftrailerid \pdftrailerid{} \fi
\ifdefined\pdfsuppressptexinfo \pdfsuppressptexinfo=15 \fi
\input{glyphtounicode}
\renewcommand{\subsectionmark}[1]{}
\titleformat{\section}{\large\bfseries}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt minus 2pt}{5pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 1pt}{3pt}
\setlist{leftmargin=1.75em,itemsep=3pt,topsep=4pt,parsep=0pt}
\newtheorem{lemma}{Lemma}
\newtheorem{theorem}{Theorem}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textsc{doi}:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries A 5/2-Competitive Algorithm for\\[3pt]
Closed Online TSP with Unknown Locations\par}
\vspace{10pt}
{\large AI-generated research manuscript\par}
\vspace{3pt}
{\small AI research candidate \enspace$\cdot$\enspace Version 1
 \enspace$\cdot$\enspace 23 December 2026\par}
\end{center}

\begin{abstract}
For closed online TSP with unknown locations we give a deterministic
$5/2$-competitive algorithm of polynomial total bit complexity on
arbitrary finite inputs. Each point is disclosed at release. The
server receives no prediction or end signal. We convert a static
metric TSP approximation of fixed rational ratio $\rho$ into an online guarantee of
$1+\rho$ by comparing the last batch with an open suffix of the offline
route. On two-batch inputs, suppose a policy with readable service
orders must give the time-zero batch priority if the second batch
arrives after departure. For this class the online infimum equals
one plus the static infimum. If the input has at most two distinct
release times, a checkpoint at which the server can mix the remaining
requests gives a competitive ratio of $29/12$.
\end{abstract}

\section{The problem and the guarantees}
A unit-speed server starts at a depot $o$ at time zero. A finite sequence
of requests arrives over time. At a release the server learns the new
location through its distances to the depot and all previously revealed
locations. Distances are consistent with a symmetric metric. Neither
the number of requests nor any future request location or release time
is supplied in advance. Service is instantaneous, at the requested
location and at or after release. Passing through a location does not
force service. The server may wait and must return to $o$.

Write $A$ for the completion time, including the final return, and
$C=\OPT$ for the minimum completion time of a server that knows the
whole instance and may travel before releases. Times and distances are nonnegative
rationals encoded in binary. Computation is charged separately from
travel in the event model of Section~\ref{sec:bits}.

\begin{theorem}\label{general}
For the closed online traveling salesman problem (OLTSP) with unknown
request locations, there is a deterministic online algorithm of
polynomial total bit complexity satisfying $2A\le 5C$ on every finite
input.
\end{theorem}

\begin{theorem}\label{transfer}
Fix a rational $\rho\ge1$. Given a deterministic polynomial-bit-time
$\rho$-approximation for static symmetric metric TSP, there exists a
deterministic polynomial-bit-time online algorithm in the same model
satisfying $A\le(1+\rho)C$ on every finite input.
\end{theorem}

The inequalities have no additive term. Empty inputs have cost zero.
The same bounds apply to every realized finite sequence when arrivals
depend on the server's past actions.

\step{Why a second route helps}
The last batch can become known while the server is away. The offline
server can already be at its first customer when the batch appears.
Charging a new round trip to the time that remains would count an
outward journey that the offline server may have completed earlier.
We use a spanning tree to capture precisely the one-way information
still available. The online server keeps its freedom to choose the
shorter of two closed routes.

\step{Two further questions}
Sections~5--8 ask what is lost by serving the old batch first after
departure. Sections~9--10 show how to exploit the freedom to change
service order when there are at most two release times.

\newpage
\section{One batch, two comparisons}

A batch $B$ consists of the outstanding labels selected at a departure.
Let $H(B)$ be the shortest static tour of their sites and the depot.
Write $W(B)$ for the weight of a minimum spanning tree on the same
points. Distinct labels may have distance zero. In particular, labels
at the depot are allowed. We include the depot as a vertex. A site tree extends to
all labels by zero edges. Merging labels at each site and deleting
cycles converts any label tree back without increasing its weight.

\subsection{Constructing the two candidates}
For the first candidate, retain one representative of each distinct
nondepot site. Run the static algorithm on their distance matrix with
the depot first. Replace each representative by its labels and insert
depot labels at the beginning. Inserting a label at distance zero
preserves the tour length by the triangle inequality. The static call
may return an empty order on the one-vertex matrix. Its resulting
closed route on the batch costs at most $\rho H(B)$.

The second candidate starts with the depot alone. From the current
vertices and the unvisited labels, choose a shortest edge $ux$ with $u$
already in the route and $x$ unvisited. Insert $x$ immediately after $u$.
Use a fixed ordering to break ties. If $v$ follows $u$, including the
closing step to the depot, the increase is at most
\[
                 d(u,x)+d(x,v)-d(u,v)\le 2d(u,x).
\]
The chosen edges form a Prim tree. Indeed, given a minimum spanning
tree containing the choices so far, adding the next edge if absent
creates a cycle. A second edge of the cycle crosses the same cut.
Replacing it preserves minimality and all earlier choices. This argument
allows zero distances. Thus the second candidate costs at most $2W(B)$.
The algorithm takes the shorter route, preferring the first in a tie.

\begin{lemma}\label{lem:two}
The selected route of length $L(B)$ satisfies
\[
         L(B)\le \rho H(B),\qquad L(B)\le 2W(B).                 \tag{1}
\]
If all members of a nonempty batch are released at or after $s$, then
\[
         H(B)\le C,\qquad W(B)\le C-s.                          \tag{2}
\]
\end{lemma}
\begin{proof}
The candidate comparison proves (1). Shortcut the entire offline
itinerary to the batch and the depot for the first bound in (2).
For the second, let $u$ be the first time the offline server actually
serves a member of $B$. Then $u\ge s$. Retain the service of every
member of $B$ on the suffix starting at $u$, and retain the final depot.
The resulting open path spans the required points and costs at most
$C-u$. Its first vertex can be a customer. No outbound depot leg is
needed to bound the tree.
\end{proof}

\subsection{Instantiating the static algorithm}
For Theorem~1 we use Christofides' algorithm~\cite{chr}. Add a minimum-weight
perfect matching on the odd-degree vertices of a minimum spanning tree.
In their cyclic order on an optimal tour, the two alternating matchings
have combined weight at most $H(B)$. This also covers two odd vertices
by using both directions of the same edge. The empty matching costs zero.
The resulting connected even multigraph admits an Euler circuit.
Shortcutting it gives a tour of cost at most $W(B)+H(B)/2\le3H(B)/2$.
We retain the Prim insertion candidate in this implementation.

\newpage
\section{Departure times and the final trip}

Consider the following variant of the waiting rule of
SmartStart~\cite{akr,krumke,liang}. At the depot, include all notifications
at the current time $t$ before making a departure decision. With no
outstanding labels the server stays at the depot. Otherwise compute the
route from Section~2, of length $L$. Depart immediately if
\[
                            L\le \rho t.                         \tag{3}
\]
If (3) fails, set an alarm for $L/\rho$. Any intervening notification
replaces the plan and the alarm. A notification at the alarm time has
priority. Once a trip starts, perform all its designated services in
order. Requests released during the trip go into the next batch,
including requests at locations visited later on the current trip.

Each trip removes at least one pending label. After the final
notification, any remaining trip in progress ends in finite time and
any pending batch has a finite alarm. The server may then remain at
the depot indefinitely. This policy needs no end-of-input test.

\begin{proof}[Proof of the bounds in Theorems 1 and 2]
Suppose there is a last trip, starting at $T$ with length $L$.
If it is the first trip, or the server waited at the depot before it,
then $T\le C$. Indeed, a final recomputation on a notification is at
time at most $C$, and the final alarm satisfies $L/\rho\le C$ by
Lemma~\ref{lem:two}. If the last recomputation was upon returning to
the depot and the server then waited, that return was earlier than
the alarm. Consequently $A=T+L\le(1+\rho)C$. The argument uses only
the final value of $L$, even if successive route lengths decrease.

It remains to consider an immediate departure on return. Let $s$ be
the start of the preceding trip. By (3), $T\le(1+\rho)s$. Every request
of the final batch arrived strictly after $s$, since the preceding
trip took all labels pending at its start. Thus $s\le C$ and
Lemma~\ref{lem:two} gives $L\le2(C-s)$. We obtain
\[
        A\le (1+\rho)s+2(C-s)
          = (1+\rho)C-(\rho-1)(C-s)\le(1+\rho)C.                \tag{4}
\]
The bound remains valid when the server returns from its
preceding trip after $C$. Taking $\rho=3/2$ proves the stated ratio
in Theorem~1. Section~\ref{sec:bits} supplies the bit bounds for both theorems.
\end{proof}

\step{An arrival at the alarm}
On a line with depot $0$, let a request at $3$ arrive at time zero.
At time $4$ another request arrives at $3$, just as the alarm rings.
Both labels join the same trip. A request at $2$ then arrives at time $5$.
For $\rho=3/2$ the server returns at $10$ and immediately leaves again,
finishing at $14$. The offline server can wait at $3$ until time $4$,
serve both labels there, and serve the last label at time $5$ on the
way home. That second request also forces $C\ge4+3=7$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[slate,dashed] (4.9,.39)--(4.9,1.2);
\draw[slate,dashed] (7.15,0)--(7.15,1.2);
\node[anchor=east] at (1.7,1.2) {Offline};
\node[anchor=east] at (1.7,0) {Online};
\draw[slate,thick] (1.9,1.2)--(5.65,1.2);
\draw[sea,very thick] (5.65,1.2)--(7.15,1.2);
\draw[slate,dotted,thick] (1.9,0)--(4.9,0);
\draw[ink,thick] (4.9,0)--(9.4,0);
\draw[rust,very thick] (9.4,0)--(12.4,0);
\foreach \x/\y/\lab in {1.9/1.2/0,1.9/0/0,4.9/0/s=4,5.65/1.2/u=5,7.15/1.2/C=7,9.4/0/T=10,12.4/0/A=14}
  {\fill[ink] (\x,\y) circle (1.6pt);\node[above] at (\x,\y+.02) {$\lab$};}
\node[below,sea] at (6.30,1.16) {suffix};
\node[below] at (3.4,-.02) {wait};
\node[below] at (7.15,-.02) {preceding trip};
\node[below,rust] at (10.9,-.02) {last trip};
\end{tikzpicture}
\captionof{figure}{The last trip starts after the offline optimum has returned.
The suffix of length two pays for the tree used in the estimate (4).}
\end{center}

\newpage
\section{Execution and bit complexity}\label{sec:bits}

\step{Information and benchmark}
A row gives its index, release time and distances to the depot and
earlier labels in input order. Rows in a tie have a fixed order and all precede dispatch.
The table must define a symmetric distance with zero diagonal and the
triangle inequality. Labels at zero distance may share a site. A
service is an explicit action, recorded once per label. Equal times
preserve actual service order. Service and return times are rational.

For a fixed service order, from point $x$ at time $t$ the earliest
service of $y$ is at $\max\{t+d(x,y),r_y\}$, with $r_y$ its release
time. Add the last leg to $o$. Shortcutting in service order and taking
earliest times can only advance those events. Conversely direct legs
and waiting realize the recurrence. Minimizing it over permutations
therefore gives $C$, even with offline travel before releases.

\step{One call per row}
Fixed finite control operates a fixed number of binary stacks.
A step pushes one bit, pops and branches on empty, zero or one, or
halts. Input and output stacks are separate. A leaf is a zero bit
and a node is a one followed by two self-delimiting subtrees. Integers
use binary magnitudes and rationals use a signed numerator and positive
denominator in lowest terms. On $i$ input bits, $j$ transitions and
$z$ output bits charge $1+4i+j+4z$ per call plus fixed initialization
for the stream. The physical clock and motion run separately.

Pair the complete last output frame with the next row. The returned frame
contains all disclosed rows, a bit saying whether the old proposal
started strictly before the new timestamp, and a replacement proposal. The
initial frame is fixed. Already started trips are irrevocable. Otherwise
return the proposed labels to the pending set. The new instruction
gives absolute departure, service and return times. With the depot
available at $b$ and latest pending release $r$, schedule departure at
$\max\{b,r,L/\rho\}$. Thus each arrival revises precisely the unstarted
trip, even while the server is away. A tied arrival replaces an alarm
before it fires. With no new input the schedule executes automatically.
Induction over rows gives Section~3, with unchanged earlier trips and
service histories under all strictly later extensions.

\step{Static calls and total cost}
A standalone bit machine takes the depot-first matrix of distinct
sites and emits a permutation of nondepot indices, each with a
self-delimiting binary code. Simulate it for its fixed polynomial
bound, keeping halted states fixed. Each stack length is bounded by
input size plus steps. The time bound is fixed with the subroutine. The matrix dimension gives the output count.
The concrete solver implements a tree, minimum matching, Euler circuit
and shortcutting~\cite{chr,tv}. It scales rational weights to integers
and finds a minimum parity repair by budget search, odd-cut detection
and edge deletion, then compresses it to a matching.

Let $N$ be the input bit length. Recomputing from each prefix takes
$O(N)$ batch calls per update, including discarded proposals. All
rows, orders and frames have polynomial size. The product of all input
denominators times the fixed numerator of $\rho$ accommodates all clock
values. Its bit length is $O(N)$, and each time adds at most polynomially
many legs to a release or alarm. Hence all arithmetic and the sum over
at most $N$ updates have polynomial bit cost.

\newpage
\section{Priority after departure}\label{model}

The proof of Theorem~2 used an entire old trip to separate consecutive
batches. For a converse we need only a restriction on the actual order
of service. A policy may change routes, wait away from the depot and
return any number of times.

\step{The class}
Every policy considered in this section is deterministic, feasible
and of polynomial total bit cost on \emph{all} finite calendars.
Its actions through $u$ depend only on the input through $u$.
Consider an input consisting of an initial batch at time zero and a
second batch at $t>0$. If the server has been away from the depot at
any instant strictly before $t$, require every initial service to
precede every second-batch service. This applies even if the server
has returned before $t$. It imposes no depot visit between batches.
An arrival coinciding with first departure need not trigger priority.

\step{A readable service order}
There is a fixed polynomial-time recorder. Starting with a fixed bit
string, it updates the retained string on each row using only that
string and the row. A fixed polynomial-time reader of the resulting
string lists the identifiers in actual service order on the continuation
with no further arrivals. Both bounds are in the length of the prefix.
The observation is required on every legal prefix, even one ending
within a tie. In that case the reader describes what would happen
if the tie ended there. It is a tool of the simulator. The online
server receives no indication of future silence.

\begin{theorem}\label{reverse}
Suppose such a policy satisfies $A\le\beta C$ on all inputs with at
most two distinct release times. For every fixed $\eta>0$ there is
a deterministic polynomial-time $(\beta-1+\eta)$-approximation for
static symmetric metric TSP. For this priority class the infimum
competitive ratio equals one plus the static infimum, whether the
performance requirement covers all calendars or only those with
at most two release times.
\end{theorem}

\step{Why the forward policy belongs}
In Section~3 all labels pending at departure are committed to the
trip. In the specified two-batch history, leaving before $t$ therefore
commits the whole initial batch. Earlier visits to the depot during
the trip do not revoke that commitment. For this controller, prior
departure means that some trip starting strictly before $t$ contains
a label at positive distance from $o$. Any leading services at the
depot take zero time. The frame of Section~4 stores all rows,
so a reader can replay the controller and complete its pending
proposal under silence. This establishes membership on arbitrary
calendars for every static program used in Theorem~2.

\step{Idea of the converse}
A long delay before the first actual service can itself pay for a
static tour. For a shorter delay we use a second batch designed to
force another traversal of the uncompleted part of a comparison
schedule. The extraction algorithm never has to observe departure.

\newpage
\section{Extracting a static tour}\label{gadget}

Take a static metric on $o$ and $n$ distinct nondepot sites. We may
assume $n>0$, as the empty order handles $n=0$. Denote the optimal
closed tour length by $H$. The reduction computes $w$, half the length
of the Prim insertion tour. Optimality and the tree bound give
\[
                        0<w\le H\le2w.
\]
Fix rational $\beta\ge1$ and $\eta>0$. Choose an integer $k\ge3$
with $k\eta\ge\beta+4$ and put $\delta=w/(2kn)$. All trials use this
same value of $\delta$.

\step{The calendars}
Make copies $0,\ldots,k-1$ sharing only $o$. Distances within a copy
are unchanged. Between copies they are the sum of the two distances to
$o$. At time zero release one request at each copied site other than
$o$. In the first trial there are no other requests. For every pair
\[
                  1\le i\le 2k,\qquad 1\le q<k,
\]
run one further trial. At time $t=iw$ release a new label for each old
site in copies $q,\ldots,k-1$, on a leaf of length $\delta$ attached
to that site. Distances to other points use the attachment edge.
These are shortest-path metrics. The time-zero rows are identical
in every trial, including row lengths and order.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,thick,>=Stealth,
 dot/.style={circle,fill=ink,inner sep=2.0pt},
 twig/.style={rectangle,solid,draw=rust,fill=white,inner sep=2.4pt}]
\node[dot,label=below:{$o$}] (o) at (0,0) {};
\foreach \x/\j in {-4/0,0/1,4/2}{
  \node[dot] (a\j) at (\x-0.69,1.18) {};
  \node[dot] (b\j) at (\x+0.69,1.18) {};
  \node[dot] (c\j) at (\x,1.96) {};
  \draw[ink] (a\j)--(c\j)--(b\j)--cycle;
  \draw[slate,thin] (o)--(a\j) (o)--(b\j);
  \node[font=\small] at (\x,2.86) {Copy \j};
}
\foreach \j in {1,2}{
  \foreach \n/\dx/\dy in {a/-.53/.13,b/.53/.13,c/0/.47}{
  \draw[rust,dashed] (\n\j)--++(\dx,\dy) node[twig] {};
  }
}
\node[font=\small,anchor=west,text=rust] at (4.72,1.64) {$\delta$};
\end{tikzpicture}
\caption{One trial with $k=3$ and $q=1$. Filled points other than $o$ are old sites.
Squares arrive together. Only some metric edges are drawn.}\label{copies}
\end{figure}

\step{The output}
Read the old labels in service order in each trial. In each copy
retain its own labels, map them back to the original sites and add the
depot at both ends. Return the cheapest of all these tours and the
input order. In particular, the simulator never chooses a release
time by inspecting the running server.

\begin{lemma}\label{projection}
Let $P$ be the sum of the $k$ extracted tour lengths in a trial,
and $D$ the length of the depot-to-depot walk in actual service order.
Without leaves $P\le D$. If service is old first in a trial with new leaves,
then $P+(k-q)H\le D+H$.
\end{lemma}

\begin{proof}
Project leaves onto their parents. For each copy send all other copies
to $o$. Each step pays for the sum of its projected lengths, by the
distance formula. With only old labels, shortcut the depot visits to obtain
$P\le D$. Under priority, split the projected walk between the last
old and first new service. Returning to $o$ and restarting there adds
at most $H$ since each parent lies within $H/2$ of $o$ along a shortest
tour. The new part projects to a full tour in each of $k-q$ copies.
\end{proof}

\newpage
\section{Paying for the extracted tour}\label{replay}

\step{Two ways to pay for the old tours}
Let $s$ be the first actual service time in the trial without leaves.
This quantity is used only in the proof. Whenever the first service
occurs at $s$, the run of completion time $A$ satisfies
\setcounter{equation}{4}
\begin{equation}\label{first}
                         s+D\le A+H.
\end{equation}
The actual motion from that service through the final return covers
the corresponding suffix of $D$. Restoring its missing first leg costs
at most $H$, since each base radius is at most $H/2$ and $\delta\le H/2$.
This argument also covers waiting or detours before the first service.

If $s\ge(k-2)H$, use the trial without leaves. An offline server can
tour the copies consecutively at cost $kH$. Lemma~\ref{projection}
and~\eqref{first} give $P\le\beta kH+H-s\le((\beta-1)k+3)H$.

Otherwise take the first multiple $t=iw$ strictly greater than $s$ and
put $q=\lfloor t/H\rfloor+1$. Then
\begin{equation}\label{grid}
                 s<t\le s+w,\qquad t\le qH\le s+2H.
\end{equation}
In particular $t<(k-1)H$, so $1\le q<k$, and $H\le2w$ gives
$i\le2k$. This trial is on the list. By causality the service at $s$
has already occurred when the leaves arrive. Every initial site is
away from $o$, so priority applies regardless of the first departure
time or any intermediate return.

The offline server completes $q$ copies at $qH$, then tours the
remaining copies, visiting each leaf from its parent and returning.
These extra steps cost $2(k-q)n\delta\le H$. Therefore $C\le(k+1)H$.
By Lemma~\ref{projection} and~\eqref{first},
\[
 \begin{aligned}
       s+P+(k-q)H&\le \beta(k+1)H+2H,\\
       P&\le ((\beta-1)k+\beta+4)H ,
 \end{aligned}
\]
where the second line uses~\eqref{grid}. In either case the output
cost is at most $P/k\le(\beta-1+\eta)H$. Only two service blocks were
needed. Without priority the cut between them need not exist.

\step{Reading a service order}
For a prefix of bit length $N$, the update and reader have fixed
polynomial bounds in $N$. Start with the fixed initial state for the empty prefix.
Simulate each update on the preceding state and the next row, then run the
reader once. A machine writing its full state uses at least that many
output steps, so each intermediate string is polynomially bounded.
There are at most $N$ rows. Decode the self-delimiting identifiers
and look up the corresponding rows by index. Feasibility guarantees a
permutation. This constructs the replay from the two machines, even
when the policy would continue indefinitely waiting at home.

\step{Cost of extraction}
The number of calendars is $1+2k(k-1)$. Each has at most $2kn$ rows.
Sums on the Prim insertion tour, division by $2kn$, the grid
multiplications, and additions of the two radii and leaf fees use
polynomially many bits. For example, summing $m$ input rationals
can use their product denominator, whose bit length is at most the
sum of their denominator lengths. The grid is fixed before any
replay. Constructing the rows, decoding orders, projecting all
$k$ copies and selecting the shortest tour are polynomial for each
fixed $k$. Neither $H$ nor $s$ is needed as advice. The output
machine receives just a static distance matrix.

\newpage
\section{Which infima coincide?}\label{infimum}

\step{Two performance domains}
Write $\mathcal S$ for rational static guarantees at least one, and
$\mathcal I=1+\mathcal S$ for the corresponding guaranteed rates of
the implemented controllers in Section~3. Let $\mathcal P_{\rm all}$
and $\mathcal P_{\rm two}$ denote the rational guarantees at least one
achieved by the class of Section~5, measured on all calendars and on
calendars with at most two release times, respectively. Only the set
on which $A\le\beta C$ is required changes. Feasibility, causality,
the service recorder and polynomial running time remain mandatory
on every finite calendar.

\step{What the extraction needs}
Let $\mathcal O$ consist of rational rates $\beta\ge1$ with the
following weaker condition. A single witness assigns every legal calendar
a completion time and a timed list serving each original label exactly
once. These times respect releases, travel from $o$ and between services,
and the final return. Histories of
services through $u$ agree for identical input through $u$. Two fixed
machines supply the service recorder and reader of Section~5 for
these same lists. A predicate at $t$ depends only on rows strictly
before $t$. It must hold if every request is away from $o$ and a
service has occurred before $t$. Require the priority implication of
Section~5 with this predicate as the departure test and the competitive
bound on calendars with at most two release times.

\begin{proof}[Conclusion of Theorem~3]
Section~5 supplies the left inclusion in
\[
       \mathcal I\subseteq\mathcal P_{\rm all}
       \subseteq\mathcal P_{\rm two}\subseteq\mathcal O .
\]
For the last inclusion, use actual service histories and take the
predicate to mean that the server was away at some time strictly
before $t$. Physical feasibility and causality give its two laws.
A witness for $\mathcal O$ need not by itself implement motion.

Sections~6--7 used only the outer conditions. Thus if a rational $x$
is a lower bound for $\mathcal S$, then $x\le\beta-1+\eta$ for
every $\beta\in\mathcal O$ and every rational $\eta>0$. A one-customer
instance forces every achievable static ratio to be at least one.
Consequently $x+1$ bounds both online sets from below. Conversely,
a lower bound $x+1$ on either set gives $x$ on $\mathcal S$ by
Theorem~2. These nonempty sets therefore satisfy
\[
   \inf\mathcal P_{\rm all}=\inf\mathcal P_{\rm two}=1+\inf\mathcal S .
\]
Rational lower bounds determine the real infima. For a real online
guarantee round upward by less than $\eta/2$ and use rational
extraction slack below $\eta/2$. No endpoint attainment is needed.
\end{proof}

\step{Role of the machine model}
The same inclusions hold for any family of feasible causal behaviors
that admits every certified batching controller and enforces the
priority and recording conditions. For the class in Section~5, one
takes the behaviors realized by actual polynomial-time policies, with
the predicate interpreted as prior physical departure. Even if other
implementations retain different internal states, the lower bound
only reads their service orders. The split in Lemma~2 need not exist
for a policy free to mix both batches.

\newpage
\section{A checkpoint on the first tour}\label{checkpoint}

\begin{theorem}\label{two}
On inputs with at most two distinct release times, there is a
deterministic polynomial-bit-time algorithm with $12A\le29C$.
\end{theorem}

Each nonempty packet contains all rows at a single time. The server knows the
promise but receives no signal saying whether a second packet will
arrive. The algorithm may mix batches after leaving the depot.

\step{An open route from a known point}
Use all currently disclosed labels and $o$. Let $a$ be the first release
time and $v$ the current vertex, possibly $o$. Compute a minimum
spanning tree $T$. Toggle membership of $v$ and $o$ in its odd-degree
set, toggling twice if $v=o$ as a vertex.
Different labels at zero distance remain distinct vertices. Add a minimum-weight perfect
matching on the resulting even set. This is the endpoint correction
for the path variant of Christofides' algorithm~\cite{chr,hoo}.
Equivalently, use a temporary edge $vo$ to identify the parity set.
Only the tree and matching enter the walk. Take an Euler trail from
$v$ to $o$, retaining the first occurrences of the required labels
and shortcutting every other visit. The starting label, if any, has
already been served. Other labels at the same point remain eligible.

\begin{lemma}\label{price}
The resulting route has length at most $C-a+C/2$, for every completion
of the input. This holds both for an initial closed tour and for an
open route after some services.
\end{lemma}
\begin{proof}
The offline suffix beginning at its first service of a disclosed label
visits all these labels and returns to $o$. It spans the tree vertices,
so $w(T)\le C-a$. Shortcut the entire offline route to a cycle on the
disclosed labels and $o$. Its length is at most $C$. On the parity set,
the two alternating matchings in cyclic order have total cost at most
$C$. Use both arcs for a set of size two, and cost zero for the empty
set. Thus the minimum matching costs at most $C/2$. Connectivity,
parity and shortcutting give the claim.
\end{proof}

\step{First packet}
At time $a$ compute the closed route above from $o$, of length $h$.
Start immediately. Follow it through the first service vertex $v$
where the distance traveled is at least $h/9$. Write $b$ for this length.
For $h=0$ take the empty prefix at $o$. All service steps, including
zero-length ones, keep the prescribed order. Each step has length at
most $h/2$ because the rest of the cycle connects its ends. The closing
step has that bound as well, so the threshold is reached before a
return step is needed. Consequently
\begin{equation}\label{clock}
       h/9\le b\le 11h/18,\qquad p=a+11h/18,\qquad R=p+h-b .
\end{equation}
Wait at $v$ until $p$. With no further input, follow the rest of the
original tour at $p$ and return to the depot at $R$.

\step{Second packet}
If another packet arrives at $a<t\le p$, keep the whole prefix even
if still en route. At $p$ use the open construction on all disclosed
labels, retaining only the unserved initial labels and the new packet.
This replaces the original tail. If $t>p$, leave both original
commands intact. Start the Prim insertion tour of the new packet from
$o$ at $\max\{t,R\}$. In particular this rule covers an arrival just
after departure from the checkpoint and an arrival exactly at $R$.

\newpage
\section{Why the checkpoint works}\label{cases}

\begin{proof}[Proof of Theorem~4]
Empty input requires no motion. Otherwise Lemma~\ref{price} gives
$a+h\le3C/2$ for the very tour used in~\eqref{clock}. With no second
packet,
\[
                      A=R\le a+3h/2\le9C/4 .
\]
When $t\le p$, the prefix is complete by $p$. Applying the open
bound at $v$ gives
\[
             A\le p+C-a+C/2
                =11h/18+3C/2\le29C/12 .
\]
When $t>p$, the offline suffix from the first service of a new label
bounds the new tree cost by $C-t$. If $t\ge R$, completion is at most
$t+2(C-t)\le2C$. For $p<t<R$,
\[
 \begin{aligned}
            A &\le R+2(C-t)\le 2C+h-b-p\\
              &\le 2C-a+5h/18\le29C/12 .
 \end{aligned}
\]
The inequalities do not divide by $C$. They include zero distances and
zero optimum.
\end{proof}

\step{Choice of the clock}
For a threshold $\lambda h$ and a decision after
$(\lambda+1/2)h$ units, the early and late estimates above have
coefficients $3/2+(3/2)(\lambda+1/2)$ and
$2+(3/2)(1/2-2\lambda)$, respectively, near $\lambda=1/9$.
They agree there. This explains the choice without an optimality
claim over other policies.

\step{Why the tree estimate matters}
On the line let the depot be zero. Release $1,2,1/2,3$ together at
$a=3/2$. The offline server can reach $3$ at time three and serve the
others on return, so $C=6$. The tour in the displayed input order
costs $h=9$, meeting both $3H/2$ and $2(C-a)$, where $H=6$.
Its checkpoint has $b=1$, $p=7$, and $R=15$. Thus those two bounds
alone would allow $A/C=5/2$. Lemma~\ref{price} rules out this choice.

\step{A timed implementation}
Present all rows with the same release time in one packet. One fixed
machine posts the first packet and a two-command schedule. Another
receives that entire frame paired with the second packet. It computes
the comparison with $p$ and outputs the full updated schedule.
Each command gives its start time, endpoints, ordered timestamped
services and end time. Started commands remain in force. At an update with $t\le p$ only the first has started.
For $t>p$ both have started.
The device can therefore retain those commands and use only the last
command of the second reply. At $t=p$ the replacement precedes dispatch.
The commands and services before $t$ are identical on both histories.

\step{Total bit cost}
The scan can close the current prefix and subtract its final radius to
measure distance traveled. The two sublists, the clocks and the timed
service lists have polynomial size. The tree and matching computations
of Section~4 now run on all disclosed labels. The first frame length
is at most the writing time of its machine. The second input adds one
pairing bit and the second packet. With the per-call fee of Section~4,
composition gives one polynomial for the total cost, including any
discarded instruction.

\newpage
\section{Comparison and verification}

\step{Waiting rules}
SmartStart originated in online dial-a-ride~\cite{akr}.
The comparison in~\cite[Theorem 2.18]{krumke}, restated
in~\cite[Theorem 3]{liang}, gives for $\theta\ge\rho$ and $\theta>1$
\[
       \max\left\{\theta,\frac{\rho\theta}{\theta-1},
                                  \frac{\theta}{2}+\rho\right\}.
\]
At $\rho=3/2$ the reported optimized bound for point requests is
$(7+\sqrt{13})/4$. Section~3 takes $\theta=1+\rho$ and revises
the alarm on notifications while waiting. The open suffix in Lemma~1
pays for the tree in (4). This uses point requests with zero service
time. A spanning path need not respect pickup and delivery constraints.
Theorem~1 uses the classical $3/2$ static guarantee. A stronger
deterministic static guarantee is known~\cite{kko}. We make no claim
of priority or optimality.

\step{Evidence}
The Lean project uses one distance-row model throughout.
The general controller consumes one row at a time. The checkpoint
controller consumes one simultaneous packet per release time.
The proofs cover the selected routes, bit machines, service records
and timing rules. For Theorem~3 they include the static extraction
and equality of rational lower bounds for both performance domains.
Figure~1 uses a regression test of the controller.
The clock calculation and line example in Section~10 are illustrative. The accompanying verification record
maps all four theorems and three lemmas to their declarations.

\step{Contributions and reuse}
The project received a suffix comparison, a two-candidate rule, a
forward transfer and a fixed-clock converse in a supplied derivation.
AI systems working through Codex developed the priority reduction,
checkpoint algorithm, formalization and text, adapting earlier project
proofs for static routing and bit computations. Separate AI reviewers
examined the arguments and rebuilt the proofs on the same host.
No human proof review, peer review or independent hardware validation
is claimed. The
\href{https://github.com/LamKappa/research-results/tree/f945319d20729eb1b305760db42f7fb8f3b7b0bc/results/steiner-forests/paper}{research-results layout}
is adapted under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The content, figures, headers and metadata have changed.

\begingroup
\small
\renewcommand{\refname}{References}

\endgroup
\end{document}